\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=156mm,textheight=239mm,centering,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,71,103}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Estimating limits at infinity from Taylor coefficients},pdfauthor={Shuaipu Cheng},
  pdfsubject={Entire functions, coefficient information and asymptotic risk}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\half}{\tfrac12}
\newcommand{\eps}{\varepsilon}
\newcommand{\ces}{Ces\`aro}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}

\begin{center}
{\LARGE Estimating limits at infinity\\[3pt] from Taylor coefficients\par}
\vspace{13pt}
{\large Shuaipu Cheng\par}
Wuhan University\\[-1pt]
\href{mailto:2025202010032@whu.edu.cn}{\texttt{2025202010032@whu.edu.cn}}
\end{center}

\begin{abstract}
\noindent
We study the recovery of the limit at positive infinity of an entire
function from exact Taylor coefficients at zero. We construct a compact
family in the coefficient topology consisting of even entire functions
with rational Taylor coefficients, bounded on the real line and strictly
increasing on the positive half-line. A binary sequence determines each
coefficient of degree \(k\) through its first \(k\) bits. Finitely many ones
give limit \(1\) and finite exponential type. Infinitely many ones give
limit \(1/2\) and infinite order. For randomized adaptive estimators making
almost surely finitely many queries per output, the minimax expected
absolute error is \(1/4\) when the time limsup is taken separately at each
input. The value persists under Ces\`aro averaging. Any countable collection
of estimators consistent on the limit-one inputs converges almost surely
to the wrong value along a common deterministic subsequence on a residual
set of inputs, with the subsequence allowed to depend on the input.
A common type bound for the limit-one inputs restores pointwise recovery.
\end{abstract}

\section{The recovery problem}\label{sec:intro}

For a real entire function \(f(z)=\sum_{k\ge0}a_k(f)z^k\), suppose that
\(L(f)=\lim_{x\to+\infty} f(x)\) exists and is finite. The coefficients
determine \(L(f)\) by two successive limits,
\begin{equation}\label{eq:double}
 L(f)=\lim_{m\to\infty}\lim_{n\to\infty}\sum_{k=0}^n a_k(f)m^k .
\end{equation}
Can one replace them by a single limit of estimates, each based on finitely
many coefficients? The question becomes especially concrete when \(f\)
increases towards one of two known levels. Its values on the positive
axis would eventually distinguish the levels by a single threshold test.
Its Taylor coefficients give quite different information.

Write \(M_f(r)=\max_{|z|=r}|f(z)|\). A function has \emph{finite exponential
type} if \(M_f(r)\le C e^{\tau r}\) for some \(C,\tau>0\), and \emph{finite
order} if \(M_f(r)\le C e^{Cr^q}\) for some \(C,q>0\). We use \emph{infinite
order} for the complement of the latter condition. Let \(\A\) consist of
even entire functions with rational Taylor coefficients satisfying
\[
 f(0)=0,\qquad 0\le f(x)\le 1\quad(x\in\R),\qquad f'(x)>0\quad(x>0).
\]
Let \(\A_1\) be the members of finite exponential type with \(L=1\), and
let \(\A_{1/2}\) be those of infinite order with \(L=1/2\).
Even with the promise \(f\in\A_1\cup\A_{1/2}\), recovery fails.

\begin{theorem}[Encoding by Taylor coefficients]\label{th:code}
Put \(\Omega=\{0,1\}^{\N}\), with positions starting at \(1\), and let
\(\Fin\) and \(\Inf\) denote the streams with finitely and infinitely many
ones, respectively. There is an injection \(\omega\mapsto f_\omega\) into
\(\A\) such that
\begin{equation}\label{eq:code}
  f_\omega\in
   \begin{cases}
    \A_1 & \omega\in\Fin,\\
    \A_{1/2} & \omega\in\Inf .
   \end{cases}
\end{equation}
For every \(k\ge0\), the rational number \(a_k(f_\omega)\) can be computed
exactly from \(k\) and the first \(k\) bits. The image \(\K\) is homeomorphic
to \(\Omega\) in the topology of coefficientwise convergence.
\end{theorem}

In particular \(\K\) is compact in this topology. Each coordinate takes
only finitely many values, so giving each coordinate the discrete topology
leaves the topology on \(\K\) unchanged. All compactness statements about
\(\K\) below use coefficients.

An estimator \(T=(T_n)_{n\ge1}\) may query coefficients at arbitrary
indices chosen using earlier replies and internal randomness. The seed
law is independent of the input. For every input and every \(n\), the
procedure must return a real number after almost surely finitely many
queries, including any queries used to build retained state. Only the
replies convey information about \(f\). We assume measurability in the
seed of query events and outputs for each fixed input. There is no common
bound on the number or size of queried indices.

For \(\K_b=\K\cap\A_b\), define the two risks
\begin{equation}\label{eq:risk}
 R_b(T)=\sup_{f\in\K_b}\limsup_{n\to\infty}\E_f|T_n-b|,
 \qquad b\in\{1/2,1\}.
\end{equation}
The expectation is over the procedure's randomness. The input stays fixed
as \(n\) tends to infinity.

\begin{theorem}[Pointwise asymptotic risk]\label{th:risk}
On the fixed family of Theorem~\ref{th:code}, every estimator satisfies
\begin{equation}\label{eq:main}
 R_{1/2}(T)+R_1(T)\ge \tfrac12,\qquad
 \inf_T\sup_{f\in\K}\limsup_{n\to\infty}\E_f|T_n-L(f)|=\tfrac14 .
\end{equation}
Both assertions hold also with the errors replaced by their \ces{}
means. The same bounds and minimax values hold on \(\A_{1/2}\cup\A_1\).
\end{theorem}

The operation \(\sup_f\limsup_n\) is important. Finding a pair of
indistinguishable functions anew at each time would address
\(\limsup_n\sup_f\). In Section~\ref{sec:risk} we obtain a residual set of
fixed witnesses and a simultaneous failure statement for countably many
procedures. Section~\ref{sec:positive} explains how uniform growth
information changes the answer.

\subsection*{Prior work and scope}

Josh's MathOverflow question and clarification~\cite{mo} ask for a
universal rule using \(a_0,\ldots,a_n\) at step \(n\).
Ter\"av\"ainen~\cite{joni} excluded dependence on a fixed initial segment
and a moving window of fixed width. The public proof by
\texttt{artificialkral}~\cite{kral} resolves the deterministic problem
even for finite prefixes selected adaptively from replies. It builds a continuation
with a large limit, then damps the added term beyond a prescribed Taylor
degree. Section~\ref{sec:formal} states the precise consequence covered
by the author's Lean contribution~\cite{cheng}.

Finite information about sequences and prefix arguments appear in
Delahaye~\cite{delahaye}. In the Solvability Complexity Index hierarchy,
Colbrook~\cite[Proposition A.8]{colbrook} proves that deciding whether
a binary stream contains infinitely many ones requires two successive
limits in the general algorithm model and gives a two-limit arithmetic
procedure. For randomized algorithms and pointwise almost sure halting,
see Gazdag, Bastounis and Hansen~\cite[Definitions 6.4 and 6.10]{gbh}.
Colbrook, Mezi\'c and Stepanenko~\cite{cms} obtain a related probability
barrier for learning spectral information from trajectories. Our model
uses a common random seed for comparing two inputs.
In computable analysis, Pauly and Steinberg~\cite[Theorem 3]{ps} classify
summation on the closed unit disk from coefficients of radius of
convergence greater than one. Here the target is a limit on an unbounded
ray and no convergence rate is required.

Our main construction realizes the binary decision problem inside a
class with simultaneous arithmetic, shape and growth restrictions. A
polynomial changes the terminal value of a positive increment while
preserving a prescribed number of Taylor coefficients. At imaginary
arguments the changes have a common sign, which forces infinite order
on every stream in \(\Inf\). The statistical bounds then follow from
continuity on the resulting coefficient space.

\section{Two analytic ingredients}\label{sec:ingredients}

We first need a strictly increasing profile that is entire of finite
exponential type, has rational Taylor coefficients and grows in a
controlled direction on the imaginary axis. We then adjust its terminal
value by polynomial composition.

\begin{lemma}\label{lem:H}
Let \(s(z)=\sin(z)/z\), with \(s(0)=1\), and put
\[
 F(z)=1-s(z)^2-s'(z)^2,\qquad H(z)=\tfrac12\big(F(z)+F(2z)\big).
\]
Then \(H\in\A_1\), and
\begin{equation}\label{eq:h}
 H(z)=\tfrac59z^2+O(z^4),\qquad
 |H(z)|\le 5|z|^2\ \ (|z|\le\tfrac12),\qquad
 -H(iy)\ge\tfrac59 y^2\ \ (y\ge0).
\end{equation}
\end{lemma}

\begin{proof}
The identity \(s(z)=\int_0^1\cos(tz)\diff t\) gives exponential bounds
for \(s\) and \(s'\). Evenness of \(H\) and rationality of its coefficients
follow from the sine series. The equation \(s''+2s'/z+s=0\) gives
\begin{equation}\label{eq:Fprime}
 F'(z)=4s'(z)^2/z
\end{equation}
with a removable singularity at zero. Since \(s'(z)=-z/3+O(z^3)\), the
stated leading coefficient follows. We have \(F(0)=0\) and
\(F(+\infty)=1\), since \(s(x),s'(x)\to0\). On the positive real axis
\(F'\ge0\). A common zero of \(s'(x)\) and \(s'(2x)\) would give
\(\sin x=x\cos x\) and \(\sin(2x)=2x\cos(2x)\). Substitution in the
double-angle identities yields \(2x\sin^2 x=0\), impossible for such
\(x>0\). Thus \(H'(x)>0\).

For \(|z|\le1\), the integral for \(s'\) gives
\(|s'(z)|\le e|z|\int_0^1t^2\diff t\le|z|\). Integrating
\eqref{eq:Fprime} along a segment gives \(|F(z)|\le2|z|^2\), hence the
disk bound for \(H\). Finally \(s'(iy)=-i\int_0^1t\sinh(ty)\diff t\).
The integral is at least \(y/3\) for \(y\ge0\), so
\(-\frac{d}{dy}F(iy)\ge4y/9\) for \(y>0\). Integration and averaging
give the last inequality in \eqref{eq:h}.
\end{proof}

\begin{lemma}[Changing the terminal value]\label{lem:poly}
Let \(D\ge2\) be an integer, \(m\ge1\) odd and \(N=mD-1\). Define
\begin{equation}\label{eq:poly}
 S(u)=\sum_{\ell=0}^{m-1}\binom N\ell u^\ell(1-u)^{N-\ell},
 \qquad B_{D,m}(v)=\int_0^v S(u)\diff u .
\end{equation}
The polynomial \(B=B_{D,m}\) has rational coefficients, \(B'(v)>0\)
on \(0\le v<1\), and \(B(1)=1/D\). Moreover,
\begin{align}
 B(v)&=v-\frac{\binom Nm}{m+1}v^{m+1}+O(v^{m+2})\quad(v\to0),\label{eq:leading}\\
 |B(v)|&\le\tfrac54|v|\qquad (|v|\le 2^{-2D}),\label{eq:disk}\\
 -B(-v)&\ge v+\frac{v^{m+1}}{m+1}\qquad(v\ge0).\label{eq:imag}
\end{align}
\end{lemma}

\begin{proof}
Each summand of \(S\) has integral \(1/(N+1)\) on \([0,1]\), by the
integer beta integral. Thus \(B(1)=m/(N+1)\), and positivity follows
from the term with \(\ell=0\). The omitted binomial tail \(1-S(u)\)
starts with \(\binom Nm u^m\). For \(|u|\le 2^{-2D}\),
\[
 |1-S(u)|\le
 \sum_{\ell=m}^N\binom N\ell |u|^\ell(1+|u|)^{N-\ell}
 \le 2^{2N}|u|^m\le\tfrac14 .
\]
Integration proves \eqref{eq:leading} and \eqref{eq:disk}. Differentiating
the finite sum and cancelling consecutive terms gives
\[
 S'(u)=-m\binom Nm u^{m-1}(1-u)^{N-m}.
\]
As \(m\) is odd, \(\frac{d}{dv}S(-v)\ge m v^{m-1}\) on \(v\ge0\).
Thus \(S(-v)\ge1+v^m\), proving \eqref{eq:imag}.
\end{proof}

\section{A compact family with two possible limits}\label{sec:code}

\begin{proof}[Proof of Theorem~\ref{th:code}]
Think of an unfinished increment of mass \(c_j\), where mass means the
increase from zero to the limit on the positive ray. If another one
appears, we reduce its mass to \(b_j\) and start a new increment.
For \(j\ge1\) set
\begin{equation}\label{eq:parameters}
 b_j=2^{-j-1},\qquad c_j=1-\sum_{i<j}b_i=\tfrac12+2^{-j},
 \qquad D_j=c_j/b_j=2^j+2,\qquad R_j=j\,2^{D_j+4}.
\end{equation}
The sum of all reduced masses is \(1/2\).

\smallskip
\noindent\emph{The recursion.}
Start with \(p_1=1\). Just before the \(j\)-th one, the current
function is
\[
 G_j=\sum_{i<j} I_i+c_j h_j,\qquad h_j(z)=H(z/R_j)^{p_j}.
\]
Zeros leave this function unchanged. If the \(j\)-th one appears at
position \(t_j\), put
\begin{equation}\label{eq:rec}
 m_j=2\big((3R_j)^j+t_j\big)+1,\quad
 I_j=c_j B_{D_j,m_j}(h_j),\quad p_{j+1}=p_j(m_j+1)+1.
\end{equation}
Continue with \(G_{j+1}\). Both \(m_j\) and \(p_j\) are odd. Define
\[
 f_\omega=
 \begin{cases}
  G_{r+1}, &\text{if there are exactly \(r\) ones, including \(r=0\)},\\[2pt]
  \displaystyle\sum_{j\ge1} I_j, &\text{if there are infinitely many ones}.
 \end{cases}
\]
In the first case the function is a finite sum of polynomial expressions
in dilates of \(H\). It has finite exponential type. By
Lemmas~\ref{lem:H} and~\ref{lem:poly}, each \(I_j\) increases strictly
with positive derivative for \(x>0\) and has mass \(c_j/D_j=b_j\).
The remaining term has mass \(c_{r+1}\), giving total mass \(1\).

\smallskip
\noindent\emph{Convergence and growth.}
For \(|z|\le j\), \eqref{eq:h} and \eqref{eq:parameters} give
\[
 |h_j(z)|\le \big(5\cdot 2^{-2D_j-8}\big)^{p_j}\le2^{-2D_j},
 \qquad |I_j(z)|\le\tfrac54\,2^{-2D_j}.
\]
These bounds are summable on every fixed disk after finitely many terms.
The infinite sum defines an even entire function, and differentiation
term by term gives \(f_\omega'(x)>0\) for \(x>0\).
On the real line \(0\le I_j(x)\le b_j\), so the limit of the sum on
the ray is \(\sum b_j=1/2\).

At imaginary arguments \(h_j(iy)\le0\) by \eqref{eq:h} and the oddness
of \(p_j\). All \(I_j(iy)\) are nonpositive by \eqref{eq:imag}.
At \(y_j=3R_j\) we have \(-h_j(iy_j)\ge5^{p_j}\ge5\). Consequently
\begin{equation}\label{eq:inford}
 M_{f_\omega}(y_j)\ge -I_j(iy_j)
 \ge \frac{5^{m_j+1}}{2(m_j+1)}\ge 2^{m_j}.
\end{equation}
Since \(m_j>2y_j^j\), this excludes every finite order bound.

\smallskip
\noindent\emph{Exact coefficients.}
By \eqref{eq:leading}, the first nonzero term of \(I_j-c_jh_j\)
has degree
\[
 k_j=2p_j(m_j+1)>t_j .
\]
Writing \(N_j=m_jD_j-1\), its coefficient is
\[
 -\frac{c_j}{m_j+1}\binom{N_j}{m_j}
       \left(\frac{5}{9R_j^2}\right)^{p_j(m_j+1)} .
\]
The term \(c_{j+1}h_{j+1}\) starts at degree
\(2p_{j+1}=k_j+2\), and all later increments start still higher.
Thus an update at \(t\) preserves coefficients through degree \(t\).
For infinitely many updates, the \(G_j\) converge
locally uniformly to the same sum since \(c_jh_j\to0\) on compact sets.
It follows that after reading \(k\) bits the current function already
gives \(a_k(f_\omega)\). Truncated series arithmetic uses only rational
numbers and finitely many operations.

If two streams first differ at position \(t\), the one with a one there
changes the coefficient of degree \(k_j\) just displayed. The other
stream either makes no further change or uses a strictly larger \(m_j\)
at its next one. The difference at \(k_j\) persists, proving injectivity.
Each coordinate is locally constant. Compactness of \(\Omega\) and the
Hausdorff property of the coefficient space now give the homeomorphism.
\end{proof}

\subsection*{A topological consequence}

A set is \(F_\sigma\) if it is a countable union of closed sets. The
same construction classifies three tests using the usual coefficient
topology on \(\A\).

\begin{corollary}\label{cor:fsigma}
Consider the three subsets of \(\A\) given by
\[
 \{L>3/4\},\qquad
 \{f\text{ of finite exponential type}\},\qquad
 \{f\text{ of finite order}\}.
\]
Each is relatively \(F_\sigma\), and every \(F_\sigma\) subset of
\(\Omega\) is a continuous preimage of each of them.
\end{corollary}

\begin{proof}
The first condition is equivalent to the existence of integers
\(m,N\ge1\) and a rational \(q>3/4\) such that
\(\sum_{k=0}^n a_k(f)m^k\ge q\) for all \(n\ge N\). Here we use
monotonicity and convergence at \(m\). For finite order the corresponding
closed tests are
\[
 |a_k(f)|r^k\le C\exp(Cr^d)\qquad(k\ge0,\ r=1,2,\ldots)
\]
for some positive integers \(C,d\). Necessity follows from Cauchy's
estimates. For sufficiency sum the geometric majorant at
\(r=\lceil 2|z|\rceil+1\). Fixing \(d=1\) gives the exponential type test.

All three sets pull back to \(\Fin\) under Theorem~\ref{th:code}.
To see the universality of \(\Fin\), write a given \(F_\sigma\) set as
\(\bigcup_{j\ge1}E_j\) with \(E_j\) closed and increasing. For a stream
\(\omega\), let \(d_n\) be the least \(j\le n\) for which the first
\(n\) bits admit an extension in \(E_j\), or \(n+1\) if there is none.
Then \(d_n\) is nondecreasing and bounded exactly on \(\bigcup_j E_j\),
by closedness. The stream with \(n\)-th bit \(\mathbf 1_{\{d_n>d_{n-1}\}}\),
where \(d_0=1\), depends continuously on \(\omega\) and has finite
support precisely on that union.
\end{proof}

\section{Randomized estimates on the coded family}\label{sec:risk}

A residual set contains a countable intersection of open dense sets.
In \(\K\), the set \(\K_1\) is countable and dense, while \(\K_{1/2}\)
is residual. Indeed, every binary prefix extends to a stream that is
eventually zero, and every singleton in \(\Omega\) is nowhere dense.

\begin{lemma}[Continuity of finite observations]\label{lem:continuity}
For any bounded Borel function \(\varphi\) on \(\R\) and fixed \(n\),
the function \(f\mapsto\E_f\varphi(T_n)\) is continuous on \(\K\).
\end{lemma}

\begin{proof}
Fix \(f\) and \(\delta>0\). With probability at least \(1-\delta\), all
indices used for \(T_n\) on \(f\) are at most some \(k\), by almost sure
finiteness. If \(g\) shares these first coefficients through degree \(k\),
run the two procedures with the same seed. On the indicated event, the
replies agree at every step, so the next query or stopping decision also
agrees. The outputs coincide there. The expectation difference is at most
\(2\|\varphi\|_\infty\delta\), and agreement through degree \(k\) defines
a neighborhood in \(\K\).
\end{proof}

This argument includes discontinuous tests of the output, even with
unbounded stopping times. The next lemma explains the order of the
quantifiers in the risk bound.

\begin{lemma}[Simultaneous long intervals]\label{lem:blocks}
Let \(u_{\ell,n}\colon\K\to[0,1]\) be continuous for
\(\ell,n\ge1\), and put
\[
 \alpha_\ell=\inf_{g\in\K_1}\liminf_{n\to\infty}u_{\ell,n}(g).
\]
For a residual set of \(f\in\K\) lying in \(\K_{1/2}\), there are
intervals \([p_j,q_j]\) of integers with \(q_{j-1}<p_j\),
\(q_j\ge j p_j\), and
\begin{equation}\label{eq:block}
 u_{\ell,n}(f)>\alpha_\ell-2^{-j}
 \qquad(\ell\le j,\ p_j\le n\le q_j).
\end{equation}
\end{lemma}

\begin{proof}
Fix \(j,M\). Take the union over \(p>M\) of the sets on which all
inequalities in \eqref{eq:block} hold for \(p\le n\le jp\) and
\(\ell\le j\). Each set is open by finiteness. The union contains
\(\K_1\), because all the finitely many lower bounds hold eventually at
any given \(g\in\K_1\). It is therefore dense. Intersect over \(j,M\)
and with \(\K_{1/2}\). The Baire category theorem gives a dense residual
set. Starting with \(q_0=0\), use \(M=q_{j-1}\) to choose successive
intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:risk}]
Project \(T_n\) onto \([1/2,1]\) to obtain \(Y_n\). This can only
decrease loss at either endpoint. Use the single continuous score
\(u_n(f)=2\E_f(Y_n-1/2)\), repeated for every \(\ell\) in
Lemma~\ref{lem:blocks}. Since
\[
 \E_f|Y_n-1/2|=\tfrac12u_n(f),\qquad
 \E_f|Y_n-1|=\tfrac12(1-u_n(f)),
\]
the threshold is \(\alpha=1-2R_1(Y)\). On a residual subset of \(\K\)
lying in \(\K_{1/2}\), every \(n\) in the \(j\)-th interval satisfies
\begin{equation}\label{eq:lossblock}
 \E_f|T_n-1/2|\ge\half-R_1(Y)-2^{-j-1}.
\end{equation}
This proves the risk sum bound. The larger risk is at least \(1/4\),
attained by \(T_n=3/4\) on the whole promised class.

For the \ces{} statement, at time \(n\) draw an independent index
\(J\) uniformly from \(1,\ldots,n\) and run the original procedure
through output \(J\). This is an admissible randomized estimator. Its
expected loss at each input is exactly the mean of the first \(n\)
expected losses. Applying the result just proved gives both claims,
again with equality in the minimax formula for the midpoint.
\end{proof}

\begin{corollary}[Convergence to the wrong endpoint]\label{cor:wrong}
Suppose that each of a countable family \(T^{(\ell)}\) converges in
probability to \(1\) at every \(g\in\K_1\). On a residual subset of
\(\K\) contained in \(\K_{1/2}\), there is, for each \(f\), a deterministic
subsequence \(n_j=n_j(f)\) along which
\[
 T^{(\ell)}_{n_j}\longrightarrow 1\quad\text{almost surely for every }\ell .
\]
The subsequence is common to the whole family. On the same inputs,
each procedure has limsup \ces{} mean expected absolute error at least
\(1/2\).
\end{corollary}

\begin{proof}
Apply Lemmas~\ref{lem:continuity} and~\ref{lem:blocks} to the countably
many scores
\(\Prob_f(|T^{(\ell)}_n-1|<1/r)\) indexed by pairs \((\ell,r)\)
of positive integers, in any enumeration. Every threshold is \(1\).
Take \(n_j=p_j\). For each pair the probabilities of failure are
summable along this subsequence, apart from a finite initial segment.
The first Borel--Cantelli lemma and countable intersection give the
assertion for the original outputs, on any common probability space
realizing them. No independence across times is needed.

For a fixed pair with \(r>2\), the expected error throughout the
\(j\)-th interval is eventually at least
\((1/2-1/r)(1-2^{-j})\). Its length divided by \(q_j\) tends to \(1\).
Average up to \(q_j\) and then let \(r\to\infty\).
\end{proof}

\newpage
\begin{corollary}[Probability of error]\label{cor:test}
For \(0\le\eps<1/4\), consider the risk
\[
 \sup_{f\in\K}\limsup_{n\to\infty}\Prob_f(|T_n-L(f)|>\eps).
\]
Its infimum is \(1/2\) for randomized rules and \(1\) for deterministic
rules. For \(\eps\ge1/4\) both infima are zero.
\end{corollary}

\begin{proof}
The two closed success intervals of radius \(\eps<1/4\) are disjoint.
Apply Lemma~\ref{lem:blocks} to the probability of success at endpoint
\(1\). Its threshold equals one minus the worst pointwise limsup failure
probability on \(\K_1\). Success there counts as failure at the other
endpoint, so the two worst failure probabilities sum to at least one.
A fair choice of endpoint attains \(1/2\), whereas deterministic errors
have probabilities in \(\{0,1\}\). At and above the threshold the
midpoint always succeeds.
\end{proof}

\subsection*{What changes under a fixed prior}

For every Borel probability \(\mu\) on \(\K\), some deterministic prefix
rule is eventually correct at \(\mu\)-almost every input. Indeed, list
\(\K_1=\{g_1,g_2,\ldots\}\) and let \(E_j=\{g_1,\ldots,g_j\}\).
The union of the degree-\(n\) prefix neighborhoods of these \(j\) points
decreases to \(E_j\) as \(n\to\infty\). Choose increasing \(n_j\) so that
this union \(U_j\) at \(n_j\) satisfies \(\mu(U_j\setminus E_j)<2^{-j}\).
For \(n_j\le n<n_{j+1}\) output \(1\) on \(U_j\) and \(1/2\) elsewhere,
with an arbitrary initial output. Every \(g_i\) is eventually recognized,
and almost every other point is falsely accepted only finitely often by
Borel--Cantelli. Thus any fixed prior admits a rule with zero integrated
pointwise asymptotic risk. The residual failure sets in
Corollary~\ref{cor:wrong} are statements about category.

\section{Two ways growth information helps}\label{sec:positive}

\begin{proposition}[Finite order]\label{prop:positive}
On the class of all real entire functions of finite order with a finite
limit on the positive ray, a single deterministic prefix rule converges
to that limit. No bound on the order need be supplied.
\end{proposition}

\begin{proof}
Set \(r_n=\lfloor\log_2(n+2)\rfloor\) and evaluate the Taylor polynomial
of degree \(n\) at \(r_n\). Cauchy's coefficient estimate gives
\[
 \left| f(r_n)-\sum_{k=0}^n a_k(f)r_n^k\right|
 \le M_f(2r_n)\sum_{k>n}2^{-k}=2^{-n} M_f(2r_n).
\]
For each fixed input, \(M_f(2r_n)\le C\exp(C(2r_n)^q)\) with
\((2r_n)^q=o(n)\). Thus the error tends to zero and \(r_n\to\infty\).
\end{proof}

This implements the slowly growing evaluation radius suggested by
Ter\"av\"ainen~\cite{joni}. We can also retain every infinite-order
input in \(\A_{1/2}\) if the comparison class has a common type bound.

\begin{proposition}[A common exponential type bound]\label{prop:type}
Fix \(\tau>0\). Restrict \(\A_1\) to functions satisfying
\(M_f(r)\le C_f e^{\tau r}\) for all \(r\ge0\), with arbitrary \(C_f\).
On the union of this class with all of \(\A_{1/2}\), a deterministic
prefix rule is eventually exactly correct at each input.
\end{proposition}

\begin{proof}
We first eliminate the unknown prefactor using the bound on the real
axis. On the upper half-disk of radius \(R\) put
\[
 w_R(z)=\frac{2Rz}{R^2-z^2}=\frac{R}{R-z}-\frac{R}{R+z},
 \qquad B_R=\log\max(1,C_f)+\tau R .
\]
The imaginary part of \(w_R\) is positive inside, zero on the open
diameter and \(1/\sin\theta\) at \(Re^{i\theta}\), \(0<\theta<\pi\).
Thus \(f(z)\exp(i B_R w_R(z))\) has boundary modulus at most one.
At the two corners its modulus has limsup at most one by continuity
of \(f\) and the interior sign of \(\operatorname{Im}w_R\).
The maximum principle gives
\(|f(z)|\le\exp(B_R\operatorname{Im}w_R(z))\).
Let \(R\to\infty\) for fixed \(z\), and use conjugation in the lower
half-plane, to obtain
\[
 |f(z)|\le\exp(2\tau|\operatorname{Im}z|).
\]
Fix an integer \(A>e^{2\tau}\). Cauchy's estimate at radius \(k\ge1\) gives
\begin{equation}\label{eq:separate}
 |a_k(f)|\le (A/k)^k.
\end{equation}
Any input satisfying all these inequalities has finite exponential
type, since \(k!\le k^k\) and summation gives
\(M_f(r)\le\exp(Ar)\). Output \(1\) until a violation of \eqref{eq:separate} is seen
among the first \(n\) coefficients of positive degree, and \(1/2\)
thereafter. Every infinite-order input eventually violates a test.
\end{proof}

Thus the absence of a uniform bound on the types in \(\K_1\) is
essential. Even a coarse known upper bound is enough in
Proposition~\ref{prop:type}. Each test is a rational comparison.

\section{The original prefix problem and related formulations}\label{sec:formal}

\begin{corollary}[Deterministic prefix obstruction
{\cite{kral,cheng}}]\label{cor:lean}
There are no maps \(d_n\colon\R^{n+1}\to\R\), \(n\ge0\), such that
for every real sequence \(a=(a_k)_{k\ge0}\) and every \(L\in\R\),
\[
 \left.
 \begin{aligned}
  &\sum_{k\ge0}a_k x^k\ \text{converges for all }x\in\R,\\
  &\lim_{x\to+\infty}\sum_{k\ge0}a_k x^k=L
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad
 \lim_{n\to\infty}d_n(a_0,\ldots,a_n)=L .
\]
\end{corollary}

\begin{proof}
Every member of \(\K\) satisfies the two hypotheses with \(L=L(f)\).
The proposed maps would give a deterministic estimator with both risks
in \eqref{eq:risk} zero, contradicting Theorem~\ref{th:risk}. No
regularity of the maps in their arguments is needed.
\end{proof}

\paragraph{Scope of the formalization.}
Corollary~\ref{cor:lean} is the negation of the corrected statement
\texttt{mo-166285-c2}~\cite{statement}. The author's Lean proof
\texttt{OMA.disproof}~\cite{cheng} proceeds directly. A continuation
with limit \(1\) forces a prediction above \(1/2\). Multiplying the new
increment by \(\exp(-(z/r)^{n+1})\) preserves coefficients through the
chosen degree \(n\) and returns its limit to zero. Summable bounds yield
one limiting input with predictions above \(1/2\) infinitely often.
This is the delayed damping mechanism in the earlier mathematical
argument~\cite{kral}. A parallel formalization by \texttt{vavo} is
available~\cite{vavo}. The Lean result covers the deterministic
corollary only. The coding, growth and randomized results here have
paper proofs.

\paragraph{Access to the tail.}
The earlier formulation discussed in~\cite{kral} permits a radius chosen
using the full sequence. For instance, take the largest integer
\(r\in[0,n]\) with \(|a_k|(2r)^k\le1\) for every \(k>n\).
Every fixed radius eventually qualifies by convergence at twice that
radius. The resulting Taylor truncation error at the selected radius
is at most \(2^{-n}\). Selecting this radius requires information about the entire tail.

\paragraph{Exponential Borel means.}
The obstruction has a direct summability interpretation. In the
exponential Borel method~\cite{borel} the sequence \(s_k\) of partial sums
is averaged as \(e^{-x}\sum_{k\ge0}s_kx^k/k!\). For \(f\in\K\) take
\[
 s_k=k!\,[z^k](e^z f(z))=\sum_{i=0}^k\frac{k!}{(k-i)!}\,a_i(f).
\]
The Borel mean is \(f(x)\), and multiplication by \(e^{-z}\) inverts
the transformation using the same prefix. Thus a finite adaptive
query to either sequence can be simulated by finitely many queries to
the other. The exact risks in Theorem~\ref{th:risk} carry over to
estimating the exponential Borel sum on this image family.

\subsection*{Methodology and acknowledgments}

The author thanks the participants in the MathOverflow and Left to
Solve discussions for clarifying the information constraint and sharing
proofs. OpenAI Codex was used extensively to develop the construction
and proofs, search the literature, draft the manuscript and prepare the
source. Separate AI agents proposed the analytic profile, polynomial
modification and binary encoding, and checked the estimates and
quantifiers. The earlier Lean contribution used Codex, with the model
recorded as \texttt{gpt-6.3-astra} in~\cite{cheng}. The proofs are analytic and require no numerical experiments.

\end{document}